\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cc}[1]{[X^{#1}]}
\newcommand{\bz}{\overline Z}
\newcommand{\pow}{\mathcal N}
\newcommand{\ter}{\{0,1,-1\}}
\allowdisplaybreaks[1]
\hypersetup{pdfauthor={MoZiling8},pdftitle={Height polynomials and first-order denominator recovery on rational Collatz cycles}}
\begin{document}
\title[Height polynomials and denominator recovery]{Height polynomials and first-order denominator recovery on rational Collatz cycles}
\author{MoZiling8}
\date{December 29, 2026. Research preprint, v1.0.0}

\begin{abstract}
For a positive rational Collatz cycle we compare its common denominator
with the denominator seen by the total and all cyclic single-bit readings.
When the length and weight are coprime, loss of any factor forces two
double zeros in a weighted height product. At height range $2n+2$ the
lost factor divides $5$, even with prime powers counted. We prove exact
recovery for prime-power lengths under a lifting condition, and for
mixed lengths with a sufficiently large factor of full relative order.
A second bound excludes a specified prime for more general height ranges.
The arguments use two zero coefficients over the integers, independently
of the congruences. We also give elementary criteria for detecting
the full power of five without a height hypothesis.
\end{abstract}
\maketitle

\section{Observations and statements}
Let $s$ be a primitive binary word of length $n$ and weight $K$ with
$2^n>3^K>1$. Subscripts on the word and on its states are cyclic. Consider
\[
 2z_{i+1}=3^{s_i}z_i+s_i .
\]
The composition has slope $3^K/2^n<1$ and positive intercept, hence
a unique positive rational fixed point. Each denominator divides
$2^n-3^K$, coprime to $6$. Thus the reduced denominator $Q$ is constant.
For $w_i=Qz_i$ each $w_i$ is a unit modulo $Q$. Define $Q_1$ as the
least common denominator of
\[
 \sum_i z_i,\qquad \sum_i z_i s_{i+j}\quad(0\le j<n).
\]
The lost factor is
\[
 M=Q/Q_1=\gcd\left(Q,\sum_i w_i,\left(\sum_i w_i s_{i+j}\right)_{j=0}^{n-1}\right).
\]
Problem FC6 \cite{FC} asks whether $M=Q>1$ is impossible. Our conclusions
will give $M=1$ in specified regimes. No conclusion about all words or
the positive integer Collatz conjecture follows.

Rational cycle coding is classical \cite{Lag}. Earlier work bounds
observations under a repetition hypothesis \cite{Blocks} and exhibits
partial losses \cite{Missed}. Frobenius orbits also group repeated
roots in coding theory \cite{WZ}. Here the bits at both ends of a
height polynomial turn orbit constraints into integer equalities.

Write $k_i=\sum_{0\le j<i}s_j$, extended by $k_{i+n}=k_i+K$. Rotate to
a minimum of $nk_i-Ki$, and put
\[
 h_i=nk_i-Ki,\qquad H=\max_i h_i,\qquad \min_i h_i=0.
\]
Assume $\gcd(n,K)=1$ until the final proposition. Set $\ord_1(\ell)=1$.

\begin{theorem}\label{main}
If $H\le2n$ then $M=1$. If $H=2n+2$ then $M\mid5$.
In this latter case $M=1$ under any one of the following conditions.
\begin{enumerate}
\item Write $n=5^a N$, $5\nmid N$. Either all primes $r\mid N$ have
even $\ord_r(5)$, or $2\equiv\pm5^j\bmod N$ for some $j\ge0$.
\item $n=p^b$, $p$ an odd prime other than $5$, $b\ge2$, and
$5^{\ord_p(5)}\not\equiv1\bmod p^2$.
\item $n=m p^b$ with $b\ge1$, $p$ prime, $p\nmid 5m$, $p\ge3m+5$.
For $m_0=m/5^{\nu_5(m)}$ and $r=\ord_{m_0}(5)$ assume
$\ord_{p^b}(5^r)=p^{b-1}(p-1)$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{general}
Suppose $H=2n+t$, $t\ge1$. Let $\ell\ge5$ be prime and
$n=mp^b$, $p$ prime, $b\ge1$, $p\nmid \ell m$. Put
$m_0=m/\ell^{\nu_\ell(m)}$, $r=\ord_{m_0}(\ell)$. If
\[
 \ord_{p^b}(\ell^r)=p^{b-1}(p-1),\qquad
 p>\max(4m+t+1,\,2m+2t),
\]
then $\ell\nmid M$.
\end{theorem}

For example, Theorem~\ref{main}(2) covers $11^b$ for $b\ge2$ since
$5^5\equiv100\bmod121$. Part (3) covers $11\cdot43^b$ for every
$b\ge1$. Indeed $5$ has order $42$ modulo $43$, $5^{42}\not\equiv1$
modulo $43^2$, and $5$ is coprime to $42\cdot43$. The coprimality of
$n,K$ matters. For the word $001010110100110101001011$ direct substitution
gives $(n,K,H,Q,Q_1)=(24,12,24,4825,965)$.

\section{An integer restriction and a modular product}
Set
\[
 A(X)=\sum_{i=0}^{n-1}X^{h_i},\qquad B(X)=X^H A(1/X).
\]
Write $a_j,b_j$ for their coefficients, zero outside the supports.
The $h_i$ represent every residue modulo $n$ exactly once since
$h_i\equiv-Ki$. Thus $A,B$ have binary coefficients and $H\ne2n$.
At the minimum and maximum the adjacent steps give, for $f=K,n-K$,
\begin{equation}\label{holes}
 a_f=b_f=1,\qquad \cc{f+t}AB=0\quad(H=2n+t).
\end{equation}
Indeed a pair contributing to the latter coefficient would give a
height difference $2n-f$. Modulo $n$ this determines the displacement
uniquely. For $f=K$ it is one step forward, with rise at most $n-K$,
and for $f=n-K$ one step backward, with rise at most $K$. In particular
every individual pair is forbidden over the integers.

\begin{lemma}\label{prod}
For any $q>1$ dividing $M$, take $n\lambda+K\mu=1$ and
$\theta=3^{-\lambda}2^{-\mu}$ in $\ZZ/q\ZZ$. Then
$\theta^n=1/3$, $\theta^K=1/2$, and
\begin{equation}\label{weighted}
 A(X)B(\theta X)=(1-X^n)^2(1-\theta^n X^n)^2G(X)
\end{equation}
for a polynomial $G$ over this ring. Consequently $H>2n$.
\end{lemma}
\begin{proof}
Use $2^n=3^K$ in the ring. The recurrence gives
$w_i=w_0\theta^{-h_i}$. For $0\le r<n$ set
$U_r(Y)=\sum_i w_iY^{k_{i+r}-k_i}$. Its value and derivative at $1$
vanish since the exponent is a sum of $r$ shifted bits. At $3$ the same
two vanishings follow from
$3^{k_{i+r}-k_i}w_i=2^r w_{i+r}$ by shifting the index.
The two monic square factors $(Y-1)^2,(Y-3)^2$ are comaximal since
$2$ is a unit. The pairs $(i,i+r)$ contribute
$(\theta X)^{H+Kr}U_r(3X^{-n})/w_0$ to the product.
Substitution yields \eqref{weighted} first in Laurent polynomials, then
in ordinary polynomials since the divisor has constant coefficient $1$.
Its leading coefficient is a unit. Comparing degrees gives $H\ge2n$,
and equality was excluded above.
\end{proof}

\section{The case of a quartic quotient}
Assume $H=2n+2$ and take $q=M>1$. The rise is at most $K(n-K)$, so
$n\ge9$. We have $a_0=b_0=1$, $a_2=b_2=a_n=b_n=0$ and $a_1+b_1\le1$
by uniqueness of residues. In \eqref{weighted}, $\deg G=4$,
$G_0=1$ and $G_{4-j}=\theta^{2-j}G_j$ by reversing the product
and replacing $X$ by $1/(\theta X)$. Also $G_2=0$ since the residue
$2\bmod n$ receives only displacement $r=0$, whose sum vanishes.
Reflection interchanges $A,B$ and inverts $\theta$ by a change of variable.

\begin{lemma}\label{loss}
We have $q=5$. In the orientation $a_1=0,b_1=1$,
$\theta=2$ and
\[
 G=(1+X+2X^2)^2,\quad
 (a_0,\ldots,a_5)=(1,0,0,1,1,1),\quad
 (b_0,\ldots,b_5)=(1,1,0,1,1,1).
\]
\end{lemma}
\begin{proof}
Suppose first that both first coefficients vanish. Work modulo any
prime divisor of $q$. Then $G=1+\theta^2X^4$. The order $d$ of
$\theta^2$ exceeds one since $\theta^{2K}=1/4$.
If $d$ is even, then $\theta^j\ne\pm1$ for odd $j$. Induction on odd
$j<n$ forces $a_j=b_j=0$, contrary to \eqref{holes} since at least
one of $K,n-K$ is odd. If $d$ is odd, $a_4+\theta^4 b_4=\theta^2$
forces both bits to be $1$. Then $\theta^2$ solves $u^2-u+1=0$ and has
order six in characteristic at least five, also impossible.

Orient so $a_1=0,b_1=1$. Now $a_3+\theta^3 b_3=\theta^2$ forces
both bits to be $1$ by reduction modulo a prime factor. Thus in the
original ring
\[
 1-\theta^2+\theta^3=0,\qquad
 G=1+\theta X+\theta^2 X^3+\theta^2 X^4=C(X)E(\theta X),
 \quad C=1+\frac{X^3}{1-X},\quad E=C+X.
\]
The last identity follows by clearing the two linear denominators.
Let $d=\ord_q(\theta^2)$. Then $d\nmid n$ since
$\theta^{2n}$ equals $9$ or $1/9$, neither equal to $1$.
If $d\le2$, then $\theta^4=1$ implies $q\mid15$ by raising to
$K$, hence $q=5$.

For $d>2$ define two predicted series
\[
 \widehat A=(1-X^d)C\sum_{i\ge0}a_{id}X^{id},\qquad
 \widehat B=(1-X^d)E\sum_{i\ge0}b_{id}X^{id}.
\]
Each prefactor has one unit coefficient in each residue class and
no others. Thus predictions are bits and agree at multiples of $d$.
Their weighted product is $G$ times a series in $X^d$ of constant
term one. Induct through $j<n$. Agreement at previous positions
forces all positive coefficients of this series below $j$ to vanish.
At a nonmultiple of $d$ the four sums $a_j+\theta^j b_j$ are distinct,
as $\theta^j$ is a unit different from $\pm1$. This proves agreement.
At $n$ the predicted product still has coefficient zero. The actual
one has coefficient $-2(1+\theta^n)$ and $a_n=b_n=0$. Thus
$\widehat a_n+\theta^n\widehat b_n=2(1+\theta^n)$, forcing $q$ to divide
one of $8,7,5,4$. Modulo $7$, $\theta^n=3^{\pm1}$ requires
$\theta=3$ or $5$, neither satisfying the cubic. This leaves $5$.

The cubic and $\theta^n=3^{\pm1}$ give $\theta=2$ in this orientation.
Substitution gives the stated square. At positions $4,5$ comparison
with $C,E$ gives two ones on both sides, since $2^4=1$ and $2^5=2$
in the field.
\end{proof}

\section{The two coefficient sequences}
Write $R^*(X)=X^{\deg R}R(1/X)$, $S_j=1+X+\cdots+X^{j-1}$.
Since $A\equiv S_n\bmod X^n-1$ we have $A=S_n U$ over the integers,
$U(0)=U(1)=1$, with $U$ monic. For any prime $\ell\mid M$,
cancellation in \eqref{weighted} gives in $\FF_\ell[X]$
\begin{equation}\label{U}
 U(X)U^*(\theta X)=(1-X)(1-\theta X)(1-X^n)(1-\theta^n X^n)G(X).
\end{equation}
Return to $H=2n+2$, $M=5$, in the orientation of Lemma~\ref{loss}.
Since $2^n=3^K$ modulo $5$, $4\mid n+K$ and both $n,K$ are odd.

\begin{proposition}\label{bridge}
There is a monic $P\in\FF_5[X]$ of degree $n$, with $P(0)=P(1)=1$,
such that, for $F=1-X+X^3$,
\begin{equation}\label{pair}
 A=S_n F P,\qquad P(X)P^*(2X)=(1-X^n)(1-2^n X^n).
\end{equation}
For $0\le j<n$ put $p_j=\cc{j}P,\ q_j=\cc{j}P^*$. With negative
indices set to zero,
\begin{equation}\label{bits}
 a_j=p_j+\sum_{i=0}^{j-3}p_i,\qquad
 b_j=q_j+q_{j-1}+\sum_{i=0}^{j-3}q_i .
\end{equation}
If $t_0$ is the first positive index where either sequence is nonzero,
then $6\le t_0$, $2t_0<n$, $t_0\equiv2\bmod4$,
\[
 p_{t_0}=q_{t_0}=-1,\qquad
 \{p_{2t_0},q_{2t_0}\}=\{0,1\}.
\]
Before $2t_0$ positive indices outside $2\bmod4$ vanish in both sequences.
\end{proposition}
\begin{proof}
At $X=3$ the factor $U^*(2X)$ in \eqref{U} is $1$, so $1-2X$
divides $U$. The irreducible quadratic $g=1+X+2X^2$ has roots
interchanged by $x\mapsto3/x$. Thus if $g\mid U^*(2X)$ then $g\mid U$.
Since $g^2$ divides the product, $F=(1-2X)g$ divides $U$. Substitution
gives \eqref{pair}, and $F/(1-X)=C$, $F^*/(1-X)=E$ give \eqref{bits}.

The first five positive positions vanish by Lemma~\ref{loss}.
The polynomial $1+X^n$ is ruled out by $P(1)=1$. Reflection and
odd $n$ give $2t_0<n$. For $0<j<2t_0$ one has $p_j+2^j q_j=0$.
At the first change both old values in \eqref{bits} are one.
Thus both changes are $-1$ and $2^{t_0}=-1$. Continue by induction.
Changes so far are simultaneous switches in the common cumulative
sum between zero and one, spaced at least four apart. Before adding
$p_j,q_j$ the two old values are bits. Indeed a switch one position
earlier is included only in the second old value, and a switch two
positions earlier in neither. At odd $j$ the multiplier $\pm2$ forces
both changes to vanish. At $j\equiv0\bmod4$ the old values coincide,
so opposite changes are impossible. At $j\equiv2\bmod4$ a new common
switch is allowed. Finally at $2t_0$ the cross term gives
$p_{2t_0}+q_{2t_0}=1$ with equal old bits, proving the assertion.
\end{proof}

Write $n=eN$ with $e=5^a$ and $5\nmid N$. In the algebraic closure,
$\mu_N$ denotes the $N$th roots of unity. The sets $\mu_N,3\mu_N$ are
disjoint since $N$ is odd. For $\xi\in\mu_N$, the multiplicities of
$\xi,3/\xi$ in $P$ sum to $e$ by \eqref{pair}. If $b(\xi)$ is the second,
then $0\le b(\xi)\le e$, $b(1)=e$ and $b(\xi^5)=b(\xi)$. Hence
\begin{equation}\label{Z}
 Z=\frac{P}{1-X^n}
 =\prod_{\xi\in\mu_N}
 \left(\frac{1-2\xi X}{1-\xi^{-1}X}\right)^{b(\xi)},\qquad
 \bz=\frac{P^*}{1-X^n},\qquad Z(X)\bz(2X)=1 .
\end{equation}
The product of all roots of $P$ is $-1$. Raising it to $N$ gives
$3^{N\sum b(\xi)}=-1$ and $\sum b(\xi)\equiv2\bmod4$. If every
prime of $N$ has even order for $5$, each nontrivial orbit has even
length, contradicting odd $b(1)$.

\begin{lemma}\label{norm}
The congruence $2\equiv\pm5^j\bmod N$ is impossible in \eqref{Z}
under the first-change conditions of Proposition~\ref{bridge}.
\end{lemma}
\begin{proof}
Set $L=\prod(1-\xi X)^{b(\xi)}$, $R=\prod(1-\xi^{-1}X)^{b(\xi)}$,
$D=L/R$, $J=L(-X)/R(X)$. For $s=2,4$ form
$\pow_s Z(X)=\prod_{\omega^s=1}Z(\omega Y)$ with $Y^s=X$.
A linear factor $1-zY$ contributes $1-z^sX$. By Frobenius invariance
$\pow_4 Z=D$, and $\pow_2 Z$ equals $J(X)$ or $1/J(-X)$ according
to the sign. Write $t_0=2l$ with $l$ odd.
The first nonconstant coefficient of $\pow_2 Z$ is $-2$ at $l$.
For $\pow_4 Z$ the terms below $l$ vanish since the positive singles
are at indices $2\bmod4$ and a pair needs degree at least $2t_0$ in $Y$.
At $l$ we get $4p_{2t_0}-2$ from the four single terms and the pairs
of phases $1,-1,1,-1$. Thus $\cc l J=-2$, $\cc l D=\pm2$, with no
earlier positive terms. But $Z(X)Z(2X)=J(X)D(2X)$, so
$2^l\cc l D=2$. This requires $\cc l D=\pm1$, a contradiction.
\end{proof}

\section{Prime-power lengths}
We prove Theorem~\ref{main}(2). First $P$ cannot be a polynomial in
$X^d$ for $d\mid n$, $d\ge5$. Otherwise use $A=S_n F P$ and
$S_d F=(1-X^d)C$. Its nonzero offsets are
\[
 0,\quad 3,4,\ldots,d-1,\quad d+1,d+2,
\]
one in each residue. Every nonzero offset has a predecessor within
three places. Since $d\nmid K$, $a_K=1$ forces a one at one of
$K-1,K-2,K-3$. Any such one pairs with $b_3,b_4$ or $b_5$, violating
\eqref{holes}. The offset argument is valid over the field because
different offsets cannot contribute to the same coefficient.

Let $n=p^b$ as in part (2). We may take $p\ge7$, since $3$ was handled
by the even-order criterion. Set $r=\ord_p(5)$. Binomial expansion
gives $\nu_p(5^{rp^i}-1)=i+1$ by induction. On a root of order
$p^j$, $j\ge2$, raising to $5^{rp^{j-2}}$ acts by multiplication by
a primitive $p$th root, which it fixes. This traverses its whole coset
of $\mu_p$. Each such coset makes a common choice in \eqref{Z}, so
its product in $P$ uses only powers of $X^p$. With $N'=n/p$ we obtain
\[
 P=P_0(X)V(X^p),\qquad \deg P_0=p,\quad \deg V=N'-1.
\]
Here $P_0$ uses $\mu_p$ and both constants are one. If its leading
coefficient is $\tau$, pairing roots gives
\[
 P_0(X)P_0^*(2X)=\tau(1-X^p)(1-2^p X^p).
\]
Write $A=A_0(X)W(X^p)$, $A_0=S_p F P_0$, $W=S_{N'}V$.
If $t_0\ge p$, $P_0$ has no interior terms and $P$ uses only $X^p$,
already excluded. Thus $6\le t_0<p$. Since $\deg A_0=2p+2$, the
residue $t_0$ permits only $t_0,t_0+p$. The first coefficient is
$a_{t_0}=0$. Reduction modulo $X^p-1$ shows the other is
$P_0(1)\ne0$. The entire column of $A$ in this class is therefore
$P_0(1)Y W(Y)$. Its bits and $W(0)=1$ force $P_0(1)=1$ and all
coefficients of $W$ binary. In particular $W$ is monic and $\tau=1$.

Put $v=2^p=\pm2$ in the field. Cancelling the $P_0$ identity gives
\[
 W(Y)W^*(vY)=S_{N'}(Y)^2 S_{N'}(vY)^2.
\]
The coefficients at degrees one and two on the right are
$2(1+v)$ and $3+4v+3v^2$. For $v=2,3$ these pairs are $(1,3),(3,2)$.
The linear coefficients of $W,W^*$ must respectively be $(1,0),(0,1)$.
In either case the cross term vanishes and the second coefficient
is a difference of two bits. Neither $3$ nor $2$ is possible.

\section{Full relative order and the two missing coefficients}
Assume the hypotheses of Theorem~\ref{general} and $\ell\mid M$.
The factorization below also applies to Theorem~\ref{main}(3) with
$\ell=5,t=2$. Put $e=m/m_0$ and $v=\theta^m$. Then
$v^{p^b}=1/3$ or $3$, so $v\notin\{0,1,-1\}$.
Since $p>t$ we have $t<n$ and $a_t=b_t=0$.

\begin{lemma}\label{short}
In $\FF_\ell[X]$ one has
\begin{equation}\label{shortprod}
 (1-X)(1-X^m)(1-vX^m)A=L(X)W(X^p),\quad
 L(0)=W(0)=1,\quad \deg L=2m+t+1.
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{U} the two sets of roots $\xi,\theta^{-1}/\xi$ for
$\xi\in\mu_{m_0 p^b}$ are disjoint, with combined multiplicity in
$U$ at least $e$ for each pair. If the latter root has multiplicity
$b_\xi$ in $U$, take $j_\xi=\min(e,b_\xi)$, and extract
\[
 P=\prod_\xi (1-\xi^{-1}X)^{e-j_\xi}(1-\theta\xi X)^{j_\xi}.
\]
Then $A=S_n F P$ with $\deg F=t+1$, all constants one. These factors
are over the base field by Frobenius invariance.
For fixed $\eta\in\mu_{m_0}$ write $\xi=\eta\lambda$,
$\lambda\in\mu_{p^b}$. Raising to $\ell^r$ fixes $\eta$ and is
transitive on each exact $p$-power order by the order hypothesis.
The $\lambda=1$ part is $P_0$ of degree $m$.
For each $\eta$ complete the order-$p$ group by its missing factor
at $\lambda=1$ with the common multiplicity used at order $p$.
Their product $D$ has degree $m$ and divides $(1-X^m)(1-vX^m)$.
The completed products are in $X^p$. Higher orders $p^j$ also
contribute polynomials in $X^p$ by the quotient
$(1-(zX)^{p^j})/(1-(zX)^{p^{j-1}})$ for each linear factor type.
Thus $PD=P_0 V(X^p)$, and \eqref{shortprod} follows with
\[
 L=FP_0(1-X^m)(1-vX^m)/D,\qquad W(Y)=(1-Y^{n/p})V(Y).
\]
\end{proof}

Put $c=2m+t+1$, $f_j=a_j-a_{j-m}$ and $g_j=f_j-vf_{j-m}$.
For $c\le j<p$, summing coefficients in \eqref{shortprod} gives
$g_j=L(1)$. If $p>4m+t+1$, take $j=c,c+m,c+2m$. We obtain four
successive elements of $\ter$ under $x\mapsto vx+L(1)$. Because the
map is invertible, they lie on a cycle of length at most three.
A constant nonzero difference between successive bits cannot persist
for even two steps. A two-cycle would give $v=-1$. A three-cycle
would use the three values, so summing gives $3L(1)=0$, fixing zero.
Thus $L(1)=0$.

For the sharper case $\ell=5,t=2,p\ge3m+5$, $n$ is odd. Reflect to
$v=3$ if needed. Reversing \eqref{shortprod} replaces $v$ by $v^{-1}$
and reverses the two factors on the right up to nonzero scalars.
In particular, vanishing at one is preserved. Suppose $L(1)\ne0$.
For four bits $x_0,x_1,x_2,x_3$ at $3,3+m,3+2m,3+3m$ the values
$x_{i+2}-(1+v)x_{i+1}+vx_i$ for $i=0,1$ must agree and be nonzero.
The complete list, obtained by substituting the two bit values, is
\[
\begin{array}{c|cc}v&\multicolumn{2}{c}{x_0x_1x_2x_3}\\ \hline
2&0100&1011\\3&0010&1101\end{array}.
\]
Since $a_3=1$ we get $1101$ and constant $4$.
For $v=3$ the triples giving $4$ are $101$ and $110$.
Applying this at every $c\le j<p$ gives $a_j=1$ from $3$ through
$m+3$. Consequently $b_j=1$ there as well. Indeed below degree $n$
the weighted product agrees with $C(X)E(2X)$ or its reflected version
$E(X)C(3X)$, and the known prefix with constant one can be divided out.
The $v=2$ row for the reflected sequence now contradicts
$b_3=b_{3+m}=1$. This proves $L(1)=0$ in both parameter ranges.

Cancel $1-X$ in \eqref{shortprod}. Since the new short factor has
degree $c-1$, we have $f_j=vf_{j-m}$ whenever $j\bmod p\ge c$.
Both differences must vanish as integers since $v\notin\{0,1,-1\}$.
The interval $[c,p-1]$ and its translate by $-m$ cover
$[m+t+1,p-1]$ since $p\ge c+m$. Therefore
\[
 a_j=a_{j-m},\qquad b_j=b_{j-m}
 \qquad (j\bmod p\ge m+t+1).
\]
The second equality follows by reflection $j\mapsto H-j+m$.
At $j=c-1$ the leading coefficient of $L/(1-X)$ is nonzero, so
$0\ne g_{c-1}=-v(a_{m+t}-a_t)$. Hence $a_{m+t}=1$.
For $f=K,n-K$, equation \eqref{holes} forces $b_{f-m}=0$ while
$b_f=1$. Both residues must lie in $[1,m+t]$. They sum to $p$
since $p\mid n$ and $p\nmid K$. This contradicts $p>2m+2t$,
proving Theorem~\ref{general} and completing Theorem~\ref{main}.

\section{Detecting the full power of five without heights}
The following elementary cases give a different kind of control.
\begin{proposition}
Drop the coprimality and height assumptions. Then $5\nmid M$ in
each of the following cases.
\begin{enumerate}
\item $n=5^a$ with $a\ge1$, or $n=2\cdot5^a$ with $a\ge0$ and $5\nmid K$.
\item $n=r^b$ with $r\ne5$ prime, $b\ge1$ and $\ord_n(5)=\varphi(n)$.
\item $n$ is an odd prime other than $5$, $\ord_n(5)=(n-1)/2$ is odd
and $5\nmid K(n-K)$.
\end{enumerate}
\end{proposition}
\begin{proof}
If $5\mid M$, put $u_i=w_i\bmod5$. All $u_i$ are nonzero. The
ratios $u_{i+1}/u_i$ are $3,4$ when $s_i$ is $0,1$, respectively,
so a proper period of the ratios contradicts primitivity. Put
$S=\sum_i s_i X^i$, $W=\sum_i u_i X^i$. The vanishing readings give
\[
 S(X)W(X^{-1})=0\quad\text{in }\FF_5[X,X^{-1}]/(X^n-1).
\]
For $n=5^a$ set $h=n/5$. If $(X-1)^h=X^h-1$ divides $S$, each
sum of five bits in a residue class vanishes modulo five. Thus each
class is constant, impossible. Otherwise $(X-1)^{4h}$ divides $W$,
since inversion preserves multiplicity at one. This divisor equals
$1+X^h+\cdots+X^{4h}$, so the coefficients of $W$ repeat with period
$h$, again impossible. For $n=2h$, $h=5^a$, $S(1)\ne0$ forces
$X^h-1\mid W$. Then $u_{i+h}=-u_i$ and the ratios repeat.

In case (2) all primitive $n$th roots form one Frobenius orbit.
Either $S$ or $W$ vanishes throughout it, hence is divisible by
$1+X^{n/r}+\cdots+X^{(r-1)n/r}$ and has period $n/r$.
In (3) the nontrivial roots form two orbits. Neither polynomial
vanishes on both since neither sequence is constant. Each has
nonzero values on exactly one orbit. As inversion interchanges the
orbits by odd order, $S(X)S(X^{-1})$ vanishes at every nontrivial
root. Its cyclic remainder is a scalar times $S_n$. The constant
term is $K$ and evaluation at one gives $K^2=nK$ in $\FF_5$,
the required contradiction.
\end{proof}

\section*{Scope}
The quartic argument depends on exactly $H=2n+2$. The argument
of Lemma~\ref{short} uses
transitivity at fixed complementary roots. Splitting those orbits
invalidates the specific factor $D$ used here. The companion paper
\cite{Four} treats selected split cases through a separate coefficient
obstruction.

\section*{Contributions and verification}
MoZiling8 set the research direction, posed the questions and requested
proof checks and a literature search. OpenAI Codex (GPT-6) developed the
arguments, wrote and ran the code, searched the literature and drafted
the paper. This work was generated primarily by AI. The same AI system
performed the internal checks. No independent human verification, peer
review or formal verification is claimed. The \href{https://github.com/MoZiling8/collatz-height-polynomials/releases/tag/v1.0.0}{verification package}
contains the source, checks and their expected outputs.

\end{document}